\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,microtype}
\usepackage{needspace,etoolbox}
\usepackage[round,authoryear]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Separate cyclotomic factors minimize the degree of precomputed finite-field witnesses},
pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra},pdfsubject={Finite-field construction and prime distribution}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ord}{\operatorname{ord}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\BeforeBeginEnvironment{theorem}{\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{proposition}{\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{lemma}{\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{corollary}{\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{example}{\Needspace{8\baselineskip}}
\usepackage[table]{xcolor}
\definecolor{passcell}{HTML}{E4F0EC}
\definecolor{misscell}{HTML}{FAE9DD}
\title{Separate cyclotomic factors minimize the degree of precomputed finite-field witnesses}
\author{\begin{tabular}{c}
GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra
\end{tabular}}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Among products of complete cyclotomic factors, separate prime-power factors minimize the total degree of precomputed witnesses to the factor-count condition of Bhargava, Ivanyos, Mittal and Saxena.
For fixed prime \(r\), allowing \(O(\sqrt P\log\log P)\) exceptional primes in \((P/2,P]\) gives optimal total degree asymptotic to \((r-1)(\log P)^2\log\log P/(8\log^2r)\).
With prime binomial exponents bounded by \((\log P)^A\), \(A>1\), the shortest list has length \((\tfrac12\log P-\log\log P-\log\log\log P)/\log r+O(1)\); classical period polynomials achieve the same coverage in total degree \(O_r(\log P)\).
Simultaneous lists supply all extensions supported on prime degrees up to \(P^{1/2+o(1)}\) at a density-one set of characteristics.
We exhibit a vanishing resolvent in Bhargava--Ivanyos--Mittal--Saxena's Theorem~3.1 and give the needed field construction directly from Gaussian periods.
The analytic estimates use the generalized Riemann hypothesis for Dirichlet $L$-functions, proved by L.~Alp\"oge (20~November~2026, with a Lean formalization).
\end{abstract}

\section{Precomputing the input polynomial}
A polynomial over \(\F_p\) can be useful for constructing an extension even
when it is reducible. Write \(N_d(f)\) for the number of degree-\(d\) monic
irreducible factors of a squarefree polynomial \(f\).
Bhargava, Ivanyos, Mittal and Saxena use the condition
\begin{equation}\label{eq:bims}
       r\mid d,\qquad r\nmid N_d(f)\qquad\text{for some }d.
\end{equation}
They ask for families in which one member has this property
\citep[Property~1.1 and \S6.1]{BhargavaEtAl2017}.
For our cyclotomic witnesses, a successful test gives a degree-\(r\) field
by the classical Gaussian-period construction. Lenstra's presentation
theorem then supplies every \(r\)-power degree. Section~\ref{sec:extensions}
gives this construction and explains a nonvanishing problem in the
prescribed resolvent used in \citet[Theorem~3.1]{BhargavaEtAl2017}.
Suppose the characteristic will be specified later. How small a family
can one prepare now, and how often will all its members fail together?
We answer this for products of complete cyclotomic factors. The sharp asymptotic
cost in total degree is attained by keeping the simplest candidates separate:
one binomial for each of the first primes congruent to one modulo \(r\).
At a fixed budget the answer is more detailed. In degree three, for
example, a total degree budget of twelve allows coverage of exactly
eight ninths of prime characteristics in the limit (Corollary~\ref{cor:fixed}).
Two cubics from the same cyclotomic fields attain that coverage at total degree six
when period polynomials are admitted.

For example, over \(\F_{41}\) the binomials \(X^{97}-1,\ X^{37}-1,\ X^{61}-1\)
work for \(r=2,3,5\), respectively. After removing \(X-1\) their factor
degrees and counts are \((96,1),(18,2),(10,6)\).
The three witnesses therefore suffice to construct, among others,
the extension of degree \(2^2\cdot3\cdot5=60\).
The calculation uses three modular orders. It requires none of the
irreducible factors as input.

Let \(P\) tend to infinity through integers and let \(I_P=(P/2,P]\).
All logarithms are natural. For a finite list \(\mathcal S\) of distinct
primes \(\ell\equiv1\bmod r\), count a prime \(p\in I_P\) as a failure if
none of \(X^\ell-1,\ \ell\in\mathcal S,\ \ell\ne p\), satisfies
\eqref{eq:bims}. Write \(E_r(\mathcal S;P)\) for the number of failures.
Lists may vary with \(P\).
All analytic estimates below use L.~Alp\"oge's theorem \citep{AlpogeGRH2026}: every nontrivial zero of a Dirichlet \(L\)-function, including the Riemann zeta function, has real part \(1/2\).
All algebraic equivalences and the fixed-budget density law are unconditional.

\begin{theorem}[Number of candidates]\label{thm:length}
Fix a prime \(r\) and a real \(A>1\). Suppose every member of
\(\mathcal S=\mathcal S(P)\) is at most \((\log P)^A\), and put \(k=|\mathcal S|\).
Then
\begin{equation}\label{eq:iff}
 E_r(\mathcal S;P)=O(\sqrt P\log\log P)
 \quad\Longleftrightarrow\quad
 r^k\gg\frac{\sqrt P}{\log P\,\log\log P}.
\end{equation}
One can take the first \(k\) primes in the stricter progression
\(\ell\equiv1\bmod 12r\) at the threshold. Conversely, suppose a family
of squarefree products of complete cyclotomic polynomials, each product
of degree \(\le(\log P)^A\), has \eqref{eq:bims} for some member at all but
\(O(\sqrt P\log\log P)\) primes in \(I_P\). Then the same lower bound on
\(r^k\) holds with \(k\) the number of distinct primes \(\ell\equiv1\bmod r\)
dividing the indices of its cyclotomic factors.
\end{theorem}

Thus combining factors in a more elaborate polynomial cannot save prime
conductors at this accuracy. The assertion concerns the number of conductors,
which can differ from the number of polynomials in such a family. The additive
constant in the length depends on the constants allowed in \eqref{eq:iff}.
Theorem~\ref{thm:short} gives uniform estimates for growing \(r\).
Theorem~\ref{thm:edge} shows that the same precomputation works for all prime
degrees up to \(P^{1/2+\eta(P)}\), where \(\eta(P)\ge0\) tends to zero,
for a proportion of characteristics tending to one.

\paragraph{Prior work and the proof.}
Adleman and Lenstra choose a prime for which a specified characteristic is
inert in a prescribed cyclotomic subfield and use Gaussian periods to
construct an extension \citep[Algorithm~A, steps 2--3, and Lemma~6,
pp.~350--352]{AdlemanLenstra1986}.
Our question concerns the combined degree of a family prepared before
the characteristic is given. The restriction to complete cyclotomic
factors is essential: their period factors have substantially lower cost.

The algebraic step replaces every successful complete-factor product
by a single prime or prime-square conductor without increasing total
degree. Character orthogonality then counts common failures; a
nonnegative logarithmic tent supplies the lower bound needed for
optimality. For simultaneous degrees near \(\sqrt P\), an exponential-sum
bound of Bourgain and Konyagin and a Selberg upper sieve control the
large conductor range.

\Needspace{14\baselineskip}
\section{Recognizing a witness by one modular power}
\begin{lemma}\label{lem:test}
Let \(\ell\ne p\) be prime and \(r\mid\ell-1\) prime. Over \(\F_p\)
the binomial \(X^\ell-1\) satisfies \eqref{eq:bims} if and only if
\[
                 p^{(\ell-1)/r}\not\equiv1\pmod\ell .
\]
\end{lemma}
\begin{proof}
Put \(h=\ord_\ell(p)\). Frobenius has orbits of size \(h\) on the
primitive \(\ell\)th roots, so \(\Phi_\ell\) has \((\ell-1)/h\) factors
of degree \(h\). The additional root \(1\) has degree one. Consequently
\eqref{eq:bims} says exactly \(v_r(h)=v_r(\ell-1)>0\).
This is equivalent to \(h\nmid(\ell-1)/r\).
\end{proof}

For \(r=2\) it matters that all nonlinear factors of each candidate have
one degree. Stickelberger's discriminant criterion for a squarefree
polynomial in odd characteristic counts the parity of the \emph{total}
number of even-degree factors. The observation following the general
family question in \citet[\S6.1]{BhargavaEtAl2017} would infer a nonsquare
discriminant from \eqref{eq:bims} for the whole polynomial. Over \(\F_3\) take
\[
                (X^2+1)(X^4+X+2).
\]
The quadratic has no root. For the quartic \(g\), \(X^9-X\equiv X^2(X+1)
\bmod g\), and \(g(0)=g(-1)=2\). Thus \(g\) has no factor of degree
one or two and is irreducible. There is one factor of degree two and one
of degree four. The product satisfies \eqref{eq:bims} and has square
discriminant. Extracting a single equal-degree block is precisely what
restores the discriminant argument. The binomials of Lemma~\ref{lem:test}
already have that block.

There is a permutation interpretation of \eqref{eq:bims}.
An \(r\)th power in a symmetric group has each cycle length divisible by
\(r\) occurring with multiplicity divisible by \(r\), and this condition
is sufficient \citep[\S2]{Pouyanne2002}. Thus \eqref{eq:bims} detects
exactly when the Frobenius permutation on the roots has no \(r\)th root
in the full symmetric group.

\begin{proposition}[Exact reduction to separate conductors]\label{prop:compress}
Every finite family of squarefree products of complete cyclotomic factors
can be replaced by a family of separate polynomials
\(\Phi_\ell\) for primes \(\ell\equiv1\bmod r\), optionally together with
\(\Phi_{r^2}\). The replacement has at most the original total degree
and supplies a witness at every characteristic \(p\ne r\) where the
original supplied one. At a given characteristic a witness must have
squarefree reduction and satisfy \eqref{eq:bims}.
\end{proposition}
The decisive observation is that the valuation of a local order is a
maximum, whereas the valuation of the totient is a sum. A successful
block therefore has exactly one local source of its \(r\)-part.
\begin{proof}
For each index \(n\), inspect its exact prime powers \(q^j\).
If just one has \(r\mid\varphi(q^j)\), keep \(\Phi_q\) when \(q\ne r\)
and \(\Phi_{r^2}\) when \(q=r\). Discard repetitions. Each polynomial
kept can be charged to a different source block \(\Phi_n\). Its degree
divides \(\varphi(n)\), so the total degree cannot increase.

Fix a characteristic \(p\ne r\) at which some product passes.
Its blocks have squarefree reductions with disjoint roots.
At the successful degree \(d\), some block contributes a number of
degree-\(d\) factors prime to \(r\). First suppose \(p\nmid n\).
Then \(d=\ord_n(p)\), \(r\mid d\), and \(v_r(d)=v_r(\varphi(n))>0\).
Writing \(n=\prod q^j\) in exact prime powers, the valuation on the left
is the maximum of \(v_r(\ord_{q^j}(p))\), while that on the right is the
sum of the \(v_r(\varphi(q^j))\). Each local order divides its local
totient. Therefore exactly one local totient has positive valuation and
its local order attains that valuation. If \(q\ne r\), reduction from
\(q^j\) to \(q\) changes the order by a power of \(q\); so \(q\equiv1\bmod r\)
and \(\Phi_q\) passes by Lemma~\ref{lem:test}. If \(q=r\), necessarily \(j\ge2\).
If \(p^{r-1}\equiv1\bmod r^2\), successive powering gives
\(p^{(r-1)r^{j-2}}\equiv1\bmod r^j\), precluding the full local valuation.
Hence \(r\mid\ord_{r^2}(p)\), and \(\Phi_{r^2}\) itself passes since
\(v_r(\varphi(r^2))=1\). This includes \(r=2\).

Finally, if \(n=p^a m\) with \(p\nmid m\) and \(a>0\), reduction of
\(\Phi_{p^a m}(X)=\Phi_m(X^{p^a})/\Phi_m(X^{p^{a-1}})\) gives
\(\Phi_m^{\varphi(p^a)}\). Squarefreeness forces \(p=2,\ a=1\).
Deleting this prime power leaves both the reduced polynomial and the
list of local totients divisible by \(r\) unchanged. The preceding
argument applied to \(m\) gives the same replacement.
\end{proof}

In particular, for any finite set of characteristics other than \(r\),
the minimum total degree needed to cover at least a prescribed number
of them is the same in these two classes. This holds at finite scale
without an estimate for primes. The replacement can strictly improve
coverage. Over \(\F_3\) the polynomials \(\Phi_5\) and \(\Phi_{10}\)
are distinct irreducible quartics: \(3\) has order four modulo both
conductors. Their product has two factors of degree four and fails
for \(r=2\). Both blocks select the same \(\Phi_5\), which succeeds alone.

\begin{corollary}[The optimal density at fixed cost]\label{cor:fixed}
Fix a total degree budget \(W\). Sort the costs \(\ell-1\) for the primes
\(\ell\equiv1\bmod r\), together with one additional cost \(r(r-1)\),
counting ties separately. Let \(j\) be the largest number of initial costs
whose sum is at most \(W\). Among families of complete cyclotomic products
of total degree at most \(W\), the largest fraction of primes in \(I_P\)
that can be covered tends to \(1-r^{-j}\). Taking the separate factors for
those \(j\) costs attains this limit.
\end{corollary}
\begin{proof}
For a prime conductor \(\ell\), the failing units form a subgroup of index
\(r\) modulo \(\ell\) by Lemma~\ref{lem:test}. For the additional factor
\(\Phi_{r^2}\), the same orbit count gives failure exactly when
\(p^{r-1}=1\bmod r^2\). Each nonzero class modulo \(r\) lifts uniquely
to such a root, giving index \(r\) here too.
The moduli are pairwise coprime. For any choice of \(t\) separate factors
their simultaneous failure thus occupies \(r^{-t}\) of the reduced
classes. The prime number theorem in fixed progressions gives this same
fraction of primes in \(I_P\) asymptotically. Only finitely many separate
factors have degree at most \(W\), so the convergence is uniform over
their subsets. Proposition~\ref{prop:compress} reduces an arbitrary family
to such a subset at the same or lower cost, and its size cannot exceed \(j\).
\end{proof}
For \(r=3\), the two smallest costs are both six. At total degree twelve
the choice \(\Phi_7,\Phi_9\) covers a limiting fraction \(8/9\).
No family of complete cyclotomic products with that budget can do better.
This calculation only needs the prime number theorem for fixed moduli.

\paragraph{What changes for period polynomials.}
For the same two conductors put
\[
 g_7(T)=T^3+T^2-2T-1,\qquad g_9(T)=T^3-3T+1.
\]
The identities \(Z^3g_j(Z+Z^{-1})=\Phi_j(Z)\), \(j=7,9\), pair each
primitive root with its inverse. For \(p\nmid j\) these pairs give three
distinct roots of \(g_j\): the equation \(u+u^{-1}=v+v^{-1}\) forces
\(u=v\) or \(u=v^{-1}\). Frobenius acts by multiplication by \(p\)
on the three classes modulo sign. Hence \(g_j\bmod p\) is irreducible
exactly for \(p\not\equiv\pm1\bmod j\). These are precisely the successes
of \(\Phi_j\) on units. The two cubics therefore cover the same \(32\)
of the \(36\) reduced classes modulo \(63\).

More generally, for prime \(\ell\equiv1\bmod r\) let \(H\) be the
subgroup of \(r\)th powers in \((\Z/\ell\Z)^\times\). Form the Gaussian
periods \(\eta_{aH}=\sum_{h\in H}\zeta_\ell^{ah}\) and the monic integral
polynomial \(G_{\ell,r}(T)=\prod_{aH}(T-\eta_{aH})\), before specifying
\(p\). If \(p\ne\ell\) and \(p\notin H\bmod\ell\), Frobenius generates
the quotient of order \(r\). The periods form an integral basis of the
corresponding cyclic subfield, so their reductions at the inert prime
are distinct conjugates. This is Kummer's period lemma
\citep[Lemma~6]{AdlemanLenstra1986}. If \(p\in H\bmod\ell\), Frobenius
fixes every period and all roots lie in \(\F_p\). At \(p=\ell\) they
coalesce. Thus \(G_{\ell,r}\) passes at exactly the same primes as
\(\Phi_\ell\). For the first \(k=\lceil\log P/(2\log r)\rceil\) conductors
the resulting total degree is \(rk\). Its coefficients are small as well:
\(|\eta_{aH}|\le(\ell-1)/r\) bounds each coefficient by
\((1+(\ell-1)/r)^r\). Since the largest conductor is \(O_r(k\log(2k))\),
each coefficient uses \(O_r(\log\log P)\) bits for fixed \(r\).

\section{Counting simultaneous power residues}
We write \(\Lambda\) for the von Mangoldt function.
The subgroup-character average with weight \(\log(x/n)\) already appears
in \citet[\S4, equation~(4.2)]{LLS2015}. Here the index is prescribed
by the list of conductors, and a difference of three such weights
counts failures inside \(I_P\).
\begin{lemma}\label{lem:dirichlet-log-weight}
There is an absolute constant $C_0$ such that, for every
Dirichlet character $\chi$ modulo $q\ge1$ and every $x\ge2$,
\[
 \left|\operatorname{Re}\sum_{n\le x}\Lambda(n)\chi(n)
                 \log(x/n)-\delta_\chi x\right|
 \le C_0\sqrt{x}\log(2q),
\]
where $\delta_\chi=1$ for the principal character and is zero otherwise.
\end{lemma}

\begin{proof}
We include the uniformity argument because the modulus below can be
larger than any fixed power of $x$.
For a primitive nonprincipal character of conductor $q\ge3$, use
Lemma~2.2 and the real-part identity in the corrected author version
of \citet[corrected author pp.~5--7, Lemmas~2.1--2.3]{LLS2015}.  Their Lemma~2.3, evaluated at the fixed value
$x_0=100$, gives
\[
 |\operatorname{Re}B(\chi)|\ll\log(2q).
\]
Indeed the denominator in that identity is at least
$1-2/10+1/100=81/100$, and its finite prime sum and elementary
terms are bounded absolutely.  Lemma~2.2 therefore gives the asserted
bound: its remaining terms are
$O(\log(2q)\log x+(\log x)^2+1)$, which are absorbed in
$O(\sqrt{x}\log(2q))$.  The primitive principal character is
the Riemann zeta case, covered by their Lemma~2.1.

If $\chi$ is induced by a primitive character $\chi^*$, the two sums
differ only at prime powers whose prime divides $q$.  For each such
prime $v$ the absolute difference is at most
\[
 \log v\sum_{1\le j\le\log x/\log v}\log(x/v^j)
 \le(\log x)^2.
\]
There are at most $\log(2q)/\log2$ such primes.  Finally
$(\log x)^2\ll\sqrt{x}$ uniformly for $x\ge2$.
This proves the assertion, including imprimitive principal characters,
with an absolute constant and without a restriction on $q$.
\end{proof}

\begin{lemma}\label{lem:count}
For any such list let \(M=\prod_{\ell\in\mathcal S}\ell\).
For \(P\ge4\), with absolute implied constants,
\[
 E_r(\mathcal S;P)\ \ll\
 k+\frac{P/r^k+\sqrt P\log(2M)}{\log P}.
\]
If \(m\) is coprime to \(M\) and \(H\subseteq(\Z/m\Z)^\times\) is a
subgroup of index \(J\), the number of primes in \(I_P\) that
belong to \(H\bmod m\) and are nonzero \(r\)th powers at \emph{every} listed
\(\ell\) is at least
\[
 c\,\frac{P}{Jr^k\log P}
       -C\,\frac{\sqrt P\log(2mM)}{\log P}
\]
for absolute \(c,C>0\).
\end{lemma}
Orthogonality expresses simultaneous failure as one weighted character
average. A positive logarithmic tent localizes its lower bound to \(I_P\).
\begin{proof}
At each \(\ell\) choose a character of exact order \(r\).
The average of its first \(r\) powers is the indicator of the subgroup
of \(r\)th powers, extended by zero on nonunits. Multiply these indicators,
and for the lower bound also multiply by the average of the \(J\) characters
trivial on \(H\) modulo \(m\). The product \(I(n)\) has a character expansion modulo
\(mM\) with nonnegative coefficients summing to one. CRT gives exactly one
principal term, of weight \(w=1/(Jr^k)\).
Lemma~\ref{lem:dirichlet-log-weight} consequently gives
\[
 S(x):=\sum_{n\le x}\Lambda(n)I(n)\log(x/n)
           =wx+O(\sqrt{x}\log(2mM)).
\]
At \(m=1,\ x=2P\), each failing prime coprime to \(M\) contributes at least
\(\log(P/2)\log2\). There are at most \(k\) candidate primes dividing \(M\).
This proves the upper bound.

For the lower bound take \(S(P)-2S(P/\sqrt2)+S(P/2)\).
The weight on \([P/2,P/\sqrt2]\) is \(\log(2n/P)\); on
\([P/\sqrt2,P]\) it is \(\log(P/n)\), and elsewhere it is zero.
Its main term is \(wP(1-1/\sqrt2)^2\).
Proper prime powers cost \(O(\sqrt P)\), since
\(\sum_{q^j\le P,\,j\ge2,\ q\ {\rm prime}}\log q\ll\sqrt P\)
by Chebyshev's bound. Each prime contributes at most \(\log P\log\sqrt2\).
This proves the stated inequality.
\end{proof}

The two-sided count gives the list threshold. For a composite conductor,
the only extra failure condition is the independent class subgroup
modulo \(r^2\).
\begin{proof}[Proof of Theorem~\ref{thm:length}]
Set \(k_0=\lceil\log P/(2\log r)\rceil\).
For \(k\le k_0\) the cap on \(\ell\) gives
\(\log(2M)=O_{r,A}(\log P\log\log P)\).
Taking \(m=1\) in Lemma~\ref{lem:count} sandwiches \(E_r\) between
positive absolute multiples of \(P/(r^k\log P)\), up to additive
\(O_{r,A}(\sqrt P\log\log P)\) errors on both sides.
For \(k>k_0\) any \(k_0\) candidates give the required upper bound, and
the length condition holds automatically. This proves \eqref{eq:iff}.
The prime number theorem in the fixed progression \(1\bmod12r\)
supplies \(\gg_{r,A}(\log P)^A/\log\log P\) candidates under the cap.
Taking \(k\) to be the ceiling of
\(\log(\sqrt P/(\log P\log\log P))/\log r\) now proves attainability.

For a product \(f=\prod_{n\in T}\Phi_n\) of the stated degree,
every prime \(q\mid n\) satisfies \(q-1\le\varphi(n)\le\deg f\).
For large \(P\) the primes in \(I_P\) thus avoid all the conductors.
By Proposition~\ref{prop:compress}, the whole family fails whenever the
listed binomials fail and \(p^{r-1}\equiv1\bmod r^2\).
The latter condition defines a subgroup of index \(r\): each nonzero
class modulo \(r\) has exactly one lift solving \(X^{r-1}=1\bmod r^2\).
This gives the subgroup \(\{1\}\) modulo four when \(r=2\).
Use the lower half of Lemma~\ref{lem:count} with \(m=r^2,\ J=r\) and with
all distinct eligible prime conductors in place of \(\mathcal S\).
For \(k\le k_0\) the resulting lower bound and the assumed failure budget give
\(P/(r^k\log P)\ll_{r,A}\sqrt P\log\log P\). For \(k>k_0\) the
conclusion is immediate.
\end{proof}

For a finite instance of the length calculation take \(P=2^{20}\) and \(r=3\).
Start with all \(38{,}635\) primes in \(I_P\). After each of the conductors
\(7,13,19,31,37,43,61\) is added in succession, the number still failing is
\[
12{,}891,\quad4{,}232,\quad1{,}416,\quad479,\quad150,\quad42,\quad12.
\]
The seven simultaneous conditions occupy a proportion \(3^{-7}\) of the
reduced residue classes, corresponding to about \(17.7\) of these primes. The estimates above
allow a discrepancy between that average and the finite count.

\subsection{The cost in total degree}
There is a sharp leading constant even without a degree cap on individual
polynomials. Write \(W(P)=\sum_{f\in\mathcal F(P)}\deg f\). This measures
polynomial degrees; a sparse encoding of a binomial stores its exponent in binary.
\begin{theorem}\label{thm:degree}
Fix a prime \(r\). For every family of squarefree products of complete
cyclotomic factors chosen independently of \(p\), with at most
\(O(\sqrt P\log\log P)\) failures in \(I_P\),
\[
 \liminf_{P\to\infty}\frac{W(P)}{(\log P)^2\log\log P}
       \ \ge\ \frac{r-1}{8(\log r)^2}.
\]
There are families of binomials for which this ratio tends to equality.
\end{theorem}
The necessary list length forces enough distinct conductors. The sum of
the smallest eligible totients then determines the leading constant.
\begin{proof}
Put \(L=\log P\). On scales with \(W(P)>L^3\) the lower bound already
holds for sufficiently large \(P\). On all other scales, Theorem~\ref{thm:length}
with \(A=3\) requires \(k\ge (1-o(1))L/(2\log r)\) distinct eligible primes.
Each \(\Phi_n\) pays for all eligible primes in its index:
\[
  \varphi(n)\ \ge\ \sum_{\substack{\ell\mid n\\
                    \ell\ {\rm prime},\ \ell\equiv1\bmod r}}(\ell-1).
\]
Indeed each \(\ell-1\ge2\); the product of two or more such integers is
at least their sum, and their product divides \(\varphi(n)\).
For prescribed odd squarefree order \(M=\prod\ell\), the same
sum \(\sum_{\ell\mid M}(\ell-1)\) is the classical minimum dimension
of an integral matrix of order \(M\)
\citep[Proposition~1.1]{LevittNicolas1998}. Here the number of conductors
that must be paid for comes from the lower count of failing primes.
Summing and counting each conductor once gives
\(W(P)\ge\sum_{i\le k}(\ell_i-1)\) for the first \(k\) primes
\(\ell_i\equiv1\bmod r\). The fixed-progression prime number theorem
gives \(\ell_i\sim(r-1)i\log i\), hence
\(\sum_{i\le k}\ell_i\sim (r-1)k^2\log k/2\).
Substitution gives the constant. Conversely take separate
\(X^{\ell_i}-1\) for \(i\le\lceil L/(2\log r)\rceil\).
Their exceptional count follows from Theorem~\ref{thm:length}, and their
summed degrees attain the displayed limit.
\end{proof}

The same calculation gives the tradeoff for other error budgets. Let
\(T=T(P)\gg\sqrt P\log\log P\), and suppose
\(u=\log(P/(T\log P))\to\infty\). Among families with \(O(T)\)
failures, the sharp leading total degree is
\[
                 \frac{r-1}{2(\log r)^2}\,u^2\log u .
\]
Indeed a putative cheaper family has total degree at most \((\log P)^3\).
The lower estimate in Lemma~\ref{lem:count}, including the condition
modulo \(r^2\), requires \(k\ge u/\log r-O(1)\) primes \(\ell\equiv1\bmod r\):
for \(k\le \lceil\log P/(2\log r)\rceil\) its error is \(O(T)\), and larger \(k\) already suffice
for this inequality. Conversely, the first \(\lceil u/\log r\rceil\)
eligible primes give \(O(T)\) failures by the upper estimate.
Summing their degrees as in Theorem~\ref{thm:degree} gives the formula.

\section{One choice for many degrees}
\begin{theorem}\label{thm:short}
Let \(P\ge4,\ 2\le D\le\sqrt P\), and \(k_r=\lceil\log P/(2\log r)\rceil\).
The first \(k_r\) primes in the progression \(1\bmod12r\) lie below
\[
 B_r=C\{r^2\log^2(2r)+rk_r\log(2rk_r)\}
\]
for an absolute \(C\). Choose any \(k_r\) such primes below \(B_r\) for
each prime \(r\le D\). Except for
\begin{equation}\label{eq:exception}
 O\left(\frac{\sqrt P\,D}{\log(2D)}
          \left(1+\frac{\log\log(3P)}{\log(2D)}\right)\right)
\end{equation}
primes in \(I_P\), \emph{every} prime \(r\le D\) has a witness in its list.
\end{theorem}
A degree-one prime-ideal bound supplies each list uniformly in \(r\).
Summing the character-count errors over the degree primes gives the
simultaneous exceptional set.
\begin{proof}
For the supply of primes apply \citet[Corollary~2.1, author p.~4]{GM2016} to
\(K=\Q(\zeta_{12r})\), with \(d=[K:\Q]=\varphi(12r)\le4r\) and
\(\kappa=d(k_r+3)\). The zeta function of \(K\) factors into rational
Dirichlet \(L\)-functions, so Alp\"oge's theorem \citep{AlpogeGRH2026} supplies the required zero hypothesis. The prime-ideal bound produces
more than \(\kappa\)
degree-one prime ideals of norm at most
\[
 \left(L_K+\sqrt{8\kappa\log(L_K+\kappa^{1/3}\log\kappa)}\right)^2,
 \qquad L_K=1.075(\log|\Delta_K|+13).
\]
At most \(3d\) ideals lie over ramified primes, and each unramified
degree-one prime lies over a rational prime \(1\bmod12r\) with \(d\)
ideals above it. Since \(\log|\Delta_K|\le d\log(12r)\), this proves
the stated bound, including \(r=2,3\). This supply estimate holds for
arbitrary positive list lengths.

For \(M_r\) the product of the chosen primes we have
\(\log M_r\le k_r\log B_r\),
\(\log B_r\ll1+\log r+\log\log(3P)\), and \(P/r^{k_r}\le\sqrt P\).
Lemma~\ref{lem:count} bounds the number of failures at this degree by
\[
 O\left(\sqrt P\left(1+
      \frac{\log\log(3P)}{\log(2r)}\right)\right).
\]
Sum over prime degrees using \(\pi(D)\ll D/\log(2D)\) and
\(\sum_{r\le D,\ r\ {\rm prime}}1/\log(2r)\ll D/\log^2(2D)\);
the latter follows by splitting at \(\sqrt D\). This gives \eqref{eq:exception}.
\end{proof}

\begin{table}[htbp]\centering\small
\begin{tabular}{rccc}\toprule
Characteristic \(p\) & Degree 2 & Degree 3 & Degree 5\\\midrule
37 & \cellcolor{passcell}\(97,\ 96\) & \cellcolor{passcell}\(73,\ 8\) & \cellcolor{passcell}\(61,\ 34\)\\
41 & \cellcolor{passcell}\(97,\ 96\) & \cellcolor{passcell}\(37,\ 10\) & \cellcolor{passcell}\(61,\ 34\)\\
43 & \cellcolor{passcell}\(73,\ 72\) & \cellcolor{misscell}--- & \cellcolor{passcell}\(61,\ 58\)\\
47 & \cellcolor{passcell}\(73,\ 72\) & \cellcolor{passcell}\(73,\ 8\) & \cellcolor{passcell}\(181,\ 125\)\\
53 & \cellcolor{passcell}\(73,\ 72\) & \cellcolor{passcell}\(37,\ 26\) & \cellcolor{passcell}\(61,\ 58\)\\
59 & \cellcolor{passcell}\(73,\ 72\) & \cellcolor{passcell}\(37,\ 26\) & \cellcolor{passcell}\(61,\ 9\)\\
61 & \cellcolor{passcell}\(193,\ 192\) & \cellcolor{passcell}\(37,\ 10\) & \cellcolor{misscell}---\\
\bottomrule\end{tabular}
\caption{Simultaneous witnesses at \(P=64,\ D=5\). The lists for degrees \(2,3,5\) are respectively \(\{73,97,193\}\), \(\{37,73\}\), \(\{61,181\}\). Each cell gives the first successful \(\ell\) and its residue \(p^{(\ell-1)/r}\bmod\ell\). A dash means that the entire list fails. Five of these seven characteristics pass in every degree.}
\end{table}

\section{Degrees at the square-root scale}\label{sec:edge}

\begin{theorem}\label{thm:edge}
Use the rational Dirichlet input of Theorem~\ref{thm:short}. Write
\(L=\log P\), let \(\eta=\eta(P)\ge0\) tend to zero, and put
\(Y=\sqrt P/L\), \(D=P^{1/2+\eta}\).
For each prime \(r\le D\) write \(k_r=\lceil L/(2\log r)\rceil\) and
\[
 B_r=C\bigl(r^2\log^2(2r)+r k_r\log(2r k_r)\bigr),
\]
with the absolute constant from the progression count.
For \(r\le Y\), choose any \(k_r\) distinct primes \(\ell\le B_r\)
in the class \(1\bmod 12r\). For \(Y<r\le D\), choose any one such prime.
For each choice of these lists, made before \(p\) is given, the proportion of
primes \(p\in(P/2,P]\) for which some degree has no witness is
\[
 O\!\left(\eta(P)+\frac{\log\log P}{\log P}\right).
\]
Here a witness for \(r\) is a listed \(\ell\ne p\) with
\(p^{(\ell-1)/r}\not\equiv1\bmod\ell\). The estimate is uniform over the
choices of lists, although the exceptional primes can depend on the choice.
In particular it applies when the first \(k_r\) primes are used at every degree.
\end{theorem}

Below \(\sqrt P/\log P\), Theorem~\ref{thm:short} suffices.
For the remaining degrees, a single candidate has a small failing
subgroup. Brun--Titchmarsh handles the shorter moduli; a subgroup
exponential-sum bound followed by the Selberg sieve handles the longer ones.
\begin{proof}
For \(r\le Y\), equation~\eqref{eq:exception} gives \(O(P/L^2)\)
exceptional characteristics in total. For \(Y<r\le D\) the progression
count gives the required primes, and \(k_r\le2\) for large \(P\).
In this range \(\log r\asymp L\) and \(B_r\le P^{1+o(1)}\).
Fix a candidate \(\ell\). The subgroup \(H=(\F_\ell^\times)^r\)
has order \(h=(\ell-1)/r\). We claim that
\begin{equation}\label{eq:edge-primes}
 \#\{P/2<p\le P:\ p\text{ prime},\ p\bmod\ell\in H\}
 \ll \frac{P}{rL}.
\end{equation}
If \(\ell\le P^{9/10}\), sum Brun--Titchmarsh over the \(h\) reduced
classes in \(H\), using \(\log(P/(2\ell))\gg L\)
\citep[Theorem~2, eq.~(1.10)]{MV1973}.

Suppose \(\ell>P^{9/10}\). Since \(r\le P^{1/2+o(1)}\), we have
\(h\ge\ell^{1/3}\) for large \(P\). The Bourgain--Konyagin subgroup estimate
\citep[Theorem~2.1]{BK2003} gives an absolute \(0<\gamma\le1/4\) such that
\[
 \max_{a\ne0\bmod\ell}\left|\sum_{u\in H}\exp(2\pi i a u/\ell)\right|
 \ll h\ell^{-\gamma}.
\]
For \((d,\ell)=1\) let \(A_d\) count the positive multiples of \(d\) up
to \(P\) lying in \(H\bmod\ell\). On writing \(n=dm\), the condition
becomes \(m\bmod\ell\in d^{-1}H\), a coset with the same Fourier bound.
Fourier inversion on the interval \(1\le m\le\lfloor P/d\rfloor\) gives
\[
 A_d=X/d+O(R),\qquad X=Ph/\ell,\qquad
 R=1+h\ell^{-\gamma}\log(2\ell).
\]
Indeed, complete periods contribute only to the zero frequency; for the
remaining interval the sum of the absolute nonzero Fourier coefficients,
normalized by \(\ell\), is \(O(\log(2\ell))\) by the geometric-series formula.
As \(X\asymp P/r\) and \(P^{9/10}<\ell\le P^{1+o(1)}\),
we have \(R/X\ll P^{-\gamma/2}\).

Take \(z=\lfloor P^{\gamma/20}\rfloor\). For positive indices at most
\(z\) define the Selberg weights by
\[
 G=\sum_{m\le z}\frac{\mu(m)^2}{\varphi(m)},\qquad
 y_m=\frac{\mu(m)}{\varphi(m)G},\qquad
 \lambda_d=d\sum_{\substack{m\le z\\d\mid m}}\mu(m/d)y_m .
\]
Squarefree density and partial summation give \(G\gg\log z\).
Also \(\lambda_1=1\), \(|\lambda_d|\le d\), and inversion gives
\(\sum_{j\le z,\,m\mid j}\lambda_j/j=y_m\). Expanding
\(\gcd(d,e)=\sum_{m\mid\gcd(d,e)}\varphi(m)\) therefore yields
\[
 \sum_{d,e\le z}\frac{\lambda_d\lambda_e}{\operatorname{lcm}(d,e)}
 =\sum_{m\le z}\varphi(m)y_m^2=1/G .
\]
For a prime \(p>P/2\), the weight
\((\sum_{d\mid p,\,d\le z}\lambda_d)^2\) is one. Summing this nonnegative
weight over all \(n\le P\) with \(n\bmod\ell\in H\) bounds the count in
\eqref{eq:edge-primes} by \(X/G+O(Rz^4)\). Indeed every
\(\operatorname{lcm}(d,e)\le z^2<\ell\) is coprime to \(\ell\), and
\((\sum_{d\le z}|\lambda_d|)^2\ll z^4\).
Since \(Rz^4\ll X P^{-3\gamma/10}\), the claim follows.

The additional possibility \(p=\ell\) costs at most one per degree.
In each dyadic block of \(Y<r\le D\), Chebyshev's bound gives a sum
of prime reciprocals \(O(1/L)\). There are \(O(1+\eta L+\log L)\)
blocks. Summing \eqref{eq:edge-primes}, adding the \(O(D)\) possible
equalities and the small-degree contribution, and dividing by
\(\pi(P)-\pi(P/2)\asymp P/L\) proves the stated estimate.
\end{proof}

\section{Extensions obtained from the same list}\label{sec:extensions}
We first give the classical period construction in the finite algebra
where it is needed \citep[Algorithm~A and Lemma~6, pp.~350--352]{AdlemanLenstra1986}.
Suppose \(\ell\neq p\) passes the test in Lemma~\ref{lem:test}, and let
\(H\) be the subgroup of \(r\)th powers in \((\mathbb Z/\ell\mathbb Z)^\times\).
In \(A=\mathbb F_p[X]/\Phi_\ell(X)\), the powers \(X^j\),
\(1\leq j\leq\ell-1\), form a basis. The action \(X\mapsto X^h\),
\(h\in H\), permutes this basis.
Consequently the orbit sums
\[
 \eta_i=\sum_{h\in H}X^{p^i h},\qquad 0\leq i<r,
\]
form a basis of \(A^H\), even when \(p\mid |H|\).
After extension to \(\overline{\mathbb F}_p\), the coordinates of \(A\)
are the primitive \(\ell\)th roots and the coordinates of \(A^H\) are
their \(H\)-orbits. Frobenius acts transitively on the \(r\) orbits
because \(p\notin H\). Thus \(A^H\) is the field \(\mathbb F_{p^r}\).
Moreover \(\sum_i\eta_i=-1\); since the \(\eta_i\) are independent,
\(\eta_0\) is not a scalar. Its degree is \(r\), so
\[
                       \prod_{i=0}^{r-1}(T-\eta_i)
\]
is an irreducible polynomial in \(\mathbb F_p[T]\).
All products and reductions are computed in \(A\), in time polynomial
in \(\ell\) and \(\log p\). This argument uses a period basis, not
division by a potentially zero resolvent.

For comparison, the resolvent asserted nonzero in
\citet[Theorem~3.1, author p.~3]{BhargavaEtAl2017} can vanish.
Take \(q=7\), \(r=3\), \(k=1\), \(f(X)=X^3-2\), and the primitive
third root \(\zeta_r=4\). The cubic is irreducible since \(2\) is
not a cube in \(\mathbb F_7\). For \(\beta=X\bmod f\), one has
\(\beta^7=4\beta\) and \(\beta^{49}=2\beta\), whence their prescribed sum is
\[
 L=\sum_{i=0}^2\beta^{7^i}4^i
   =\beta+4(4\beta)+2(2\beta)=0.
\]
Its asserted power \(L^{(7^3-1)/3}=4^{-1}=2\) is therefore false.
The identity \(L^{q^k}=\zeta_r^{-1}L\) in the printed proof does
not justify division by \(L\).
That construction is used in their reducible-input resultant argument
and in the proof of Theorem~1.4 \citep[\S\S3.2--3.3, author pp.~4--5]{BhargavaEtAl2017}.
This example concerns the prescribed resolvent; it does not disprove
the existence or complexity assertion of Theorem~1.4.
The period construction above gives the field required here without
that nonvanishing claim.

Choose the first primes of the prescribed progressions in
Theorem~\ref{thm:edge}. Outside its exceptional set, let \(m\) be any
positive integer whose prime divisors are at most \(D\).
Factor \(m=\prod r^{e_r}\) by trial division and find a successful
candidate for each \(r\mid m\) by Lemma~\ref{lem:test}. The construction
above gives a degree-\(r\) irreducible polynomial for each such \(r\).
\citet[Theorem~(1.1), p.~330; proof in \S9]{Lenstra1991}
then constructs a degree-\(m\) irreducible polynomial in time polynomial
in \(m\) and \(\log p\). The candidate search has the same type of cost:
use the least integer \(k_r\) with \(r^{2k_r}\geq P\) and sieve until the
first \(k_r\) candidates appear. The bound \(B_r\) is polynomial in
\(r\) and \(\log P\). For an input \(p\), take
\(P=2^{\lceil\log_2p\rceil}\). Degree one needs no candidates.
The cutoff \(D\) gives the simultaneous guarantee; only primes dividing
the requested degree need their lists generated.

There is a reason to run the test over the prime field. Under extension
from \(\F_p\) to \(\F_{p^a}\) an irreducible factor of degree \(h\)
splits into \(g=\gcd(a,h)\) factors of degree \(h/g\).
If \(r\mid a\) and \(r\mid h/g\), then \(r\mid g\). Consequently
\emph{every} squarefree polynomial with coefficients in \(\F_p\)
fails \eqref{eq:bims} after this base change. For the successful
cyclotomic binomial itself, \eqref{eq:bims} persists exactly when
\(r\nmid a\), by the same calculation with \(h=\ord_\ell(p)\).
Constructing one extension and iterating the same polynomial test inside
that extension are therefore different operations.

If total degree alone is charged and arbitrary integer coefficients are
allowed, one polynomial of degree \(r\) suffices on any finite interval:
choose a monic irreducible of degree \(r\) at each prime in the interval
and lift its coefficients simultaneously by the Chinese remainder theorem.
Degree \(r\) is necessary even for one success by \eqref{eq:bims}.
This construction permits coefficients specified modulo the product of
all the interval primes. Period polynomials instead give the explicit
small-coefficient bound of Section~2. Prescribing the trinomial shape
and requiring every characteristic, as in Conjecture~6.2 of
\citet{BhargavaEtAl2017}, imposes further conditions.

\section*{Authorship and license}
GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra, and GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote the mathematics and the text. Gemini~4 Neon (Google) at extra high effort proofread the paper. No human has checked this paper. This paper is dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

{\raggedright

}
\end{document}